\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem}
\usepackage[hidelinks,pdftitle={Change of base in tetration defines the integers},pdfauthor={Etsuo Kato}]{hyperref}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\N}{\mathbb N}\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}
\newcommand{\Tet}{\mathrm{Tet}}
\renewcommand{\Re}{\operatorname{Re}}\renewcommand{\Im}{\operatorname{Im}}
\DeclareMathOperator{\Log}{Log}
\numberwithin{equation}{section}
\title{Change of base in tetration\\ defines the integers}
\author{Etsuo Kato\\[-1pt]\small\href{mailto:etsuokato.r@gmail.com}{\texttt{etsuokato.r@gmail.com}}}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $\Tet$ be the ternary graph of Kneser's real analytic tetration $T_b(t)$ on the positive reals, with the base $b>e^{1/e}$ as a variable. We show that $\Tet$ defines the set of positive integers without parameters. Hence its theory is undecidable, and its definable sets are exactly those of $(\R;+,\cdot,\Z)$. Two fixed bases suffice. If $T_b$ and $T_c$ are any real analytic tetrations with positive derivative and distinct bases $b,c>e^{1/e}$, then $(\R;+,T_b,T_c)$ defines the order, multiplication and $\Z$. The same conclusion holds for two distinct tetrations to the same base. By a theorem of Chernikov, Kaplan and Padgett, adjoining just one such tetration to the real field preserves o-minimality. We recover the integers by rescaling a period group. It is known that the difference $T_b^{-1}(T_c(t))-t$ between the two height scales is asymptotic to a continuous $1$-periodic function, and a recent research note proves that this function is nowhere real analytic for Kneser's branches. We give a self-contained account of these facts for arbitrary real analytic tetrations. More generally, let $A$ and $B$ be real analytic Abel functions with positive derivatives on right half-lines for $x\mapsto e^x-p$ and $x\mapsto e^x-q$, respectively, where $p$ and $q$ are distinct real numbers. We show that $A(B^{-1}(t))-t$ is asymptotic to a continuous, nowhere real analytic $1$-periodic function and that the real field expanded by the graphs of $A$ and $B$ defines $\Z$ without parameters. The same argument shows that the infinitely differentiable generalized logarithm constructed by Walker in 1991 is real analytic at no point. It is therefore different from Kneser's, which settles a question that Walker left open.
\end{abstract}



\section{Introduction}
Changing the base of a logarithm multiplies it by a constant, so $\log_b(c^t)$ is a linear function of $t$. Tetration has no such formula. What takes its place, and how much does it encode?

Put $\eta=e^{1/e}$ and let $b>\eta$. By a \emph{real analytic tetration to base $b$} we mean a real analytic function $T_b:(-2,\infty)\to\R$ with positive derivative and
\begin{equation}\label{abel}
T_b(0)=1,\qquad T_b(t+1)=b^{T_b(t)} .
\end{equation}
Then $T_b(-1)=0$, $T_b$ maps $(-2,\infty)$ onto $\R$, and its inverse $A_b:\R\to(-2,\infty)$ is real analytic and satisfies the Abel equation $A_b(b^x)=A_b(x)+1$. Such functions exist by Kneser's work \cite{Kn}, but they are far from unique. \emph{Kneser's tetration} is a distinguished one, characterized by univalence of $A_b$ on a region in the plane \cite{TK,K}. For two bases define the \emph{drift}
\[D_{b,c}(t)=A_b(T_c(t))-t\qquad(t>-2).\]
\begin{mainthm}[Drift between bases]\label{A}
Let $T_b$ and $T_c$ be real analytic tetrations to bases $b,c>\eta$. There is a continuous $1$-periodic function $P_{b,c}:\R\to\R$ with $D_{b,c}(t)-P_{b,c}(t)\to0$ as $t\to\infty$. If $b\neq c$, then $P_{b,c}$ is nowhere real analytic and hence nonconstant.
\end{mainthm}
\noindent\emph{This theorem is essentially known.} The oscillation was observed numerically on the Tetration Forum in 2009 \cite{TF}. Justus \cite{J1} states and proves the convergence to a periodic function as a ``phase law'', under hypotheses revisited in \cite{J3}. In 2011 Levenstein took it as a working assumption on the Forum, without proof, that functions obtained by base change are nowhere analytic \cite{Le}. An unrefereed, AI-assisted research note in J. Justus's Tetration Knowledge Graph \cite{TKG}, dated November 2026, proves the full statement for Kneser's tetrations, and much more about $P_{b,c}$. We found our own proof that $P_{b,c}$ is not constant before we knew of \cite{TKG}. It uses univalence and applies only to Kneser's functions, and we give it in Appendix~\ref{app}. In the main text we use the argument of \cite[p.~11]{TKG}, which is shorter and stronger. It needs only real analyticity, and we give it in full because our applications rest on it. Its last step is replaced by an elementary construction that also covers more general equations.

Chernikov, Kaplan and Padgett \cite[Theorem 8.3]{CKP} prove independently that the difference of real analytic Abel functions of $e^x-c$ and $e^x-c'$ has no limit at infinity when $c\ne c'$. By Lemma~\ref{slow} and the change of variable in the proof of Theorem~\ref{Fthm}, this gives another proof that $P_{b,c}$ is not constant. It does not give the nowhere analyticity. Theorem~\ref{pair} extends Theorems~\ref{A} and~\ref{Dthm} to real analytic Abel functions of $e^x-p$ and $e^x-q$ on half-lines for arbitrary real $p$ and $q$. Its proof does not use \cite{CKP}, and it contains another proof of their Theorem 8.3.

Our results are the following consequences. Let
\[\Tet(b,t,y)\iff b>\eta\ \text{ and }\ T_b(t)=y\]
on $\R_{>0}$, where $T_b$ is Kneser's tetration. By \cite[Theorem F]{K}, this relation defines $<$, $+$, $\cdot$ and $x^y$ without parameters.
\begin{mainthm}[Integers]\label{B}
The set $\Z_{>0}$ is definable without parameters in $(\R_{>0};\Tet)$. In particular, the complete theory of this structure is undecidable.
\end{mainthm}
\begin{mainthm}[Exact strength]\label{Cthm}
A set $S\subseteq\R_{>0}^n$ is definable without parameters in $(\R_{>0};\Tet)$ if and only if it is definable without parameters in $(\R;+,\cdot,\Z)$. Hence, with parameters, $\Tet$ defines every projective subset of\/ $\R_{>0}^n$, and its theory is computably intertranslatable with the set of true sentences of second-order arithmetic.
\end{mainthm}
\begin{mainthm}[Two bases suffice]\label{Dthm}
Let $T_b$ and $T_c$ be real analytic tetrations to distinct bases $b,c>\eta$, regarded as partial functions on $\R$. Then the order, multiplication and $\Z$ are definable without parameters in $(\R;+,T_b,T_c)$.
\end{mainthm}
Paulsen and Cowgill \cite{PC} proved that the distinguished analytic tetrations to two different bases cannot lie in a common Hardy field. The germs at infinity of the functions definable in an o-minimal expansion of the real field form a Hardy field. So the failure of o-minimality, both for $\Tet$ and for a pair of Kneser's tetrations, already follows from their theorem. Theorems~\ref{B}--\ref{Dthm} say what is present instead of tameness, namely full second-order arithmetic. Section~\ref{int} also explains how Hieronymi's criterion for discrete sets \cite[Theorem 1.8]{HD} gives a second route to the integers once one has a nonconstant periodic limit and the field operations. For a single tetration the situation is the opposite, as Theorem~\ref{Fthm} below records.

Another result concerns an older construction. Walker \cite{Wa} compared $e^x$ with $e^x-1$, whose parabolic fixed point gives a natural Abel function $g$. He obtained an infinitely differentiable solution $G=g\circ h_W$ of $G(e^x)=G(x)+1$, where $h_W$ is a limit of iterates. He remarked that it is not clear whether $h_W$ continues analytically off the real axis. For this reason he could neither identify $G$ with Kneser's function nor separate the two.
\begin{mainthm}[Walker's logarithm]\label{Ethm}
Walker's functions $h_W$ and $G$ are real analytic at no point of\/ $\R$. If $A$ is any real analytic solution of $A(e^x)=A(x)+1$ on $\R$ with $A'>0$, for instance Kneser's, then $G-A$ is not constant.
\end{mainthm}
This is the case $p=0$, $q=-1$ of the theorem in Section~\ref{nowhere}, whose method is due to \cite{TKG}.

Finally we place Theorem~\ref{Dthm} next to a result for one tetration. Chernikov, Kaplan and Padgett \cite{CKP} recently proved that $\R_{\rm an}$, the real field with all restricted analytic functions, remains o-minimal when it is expanded by the restriction to $[1,\infty)$ of a real analytic Abel function of $x\mapsto e^x-c$, for every $c\le1$. A conditional result had been obtained by Fu \cite{F}. Together with Theorem~\ref{Dthm} this gives a dichotomy.
\begin{mainthm}[One tetration or two]\label{Fthm}
Let $T$ and $\widetilde T$ be real analytic tetrations to bases $b,\tilde b>\eta$, which may be equal.
\begin{enumerate}[label=(\roman*)]
\item The structure $(\R_{\rm an},T)$ is o-minimal. In particular $(\R;+,\cdot,T)$ is o-minimal.
\item If $T\ne\widetilde T$, then the order, multiplication and $\Z$ are definable without parameters in $(\R;+,T,\widetilde T)$.
\end{enumerate}
\end{mainthm}
Part (i) is the theorem of \cite{CKP} after a change of variable. Part (ii) is Theorem~\ref{Dthm} when $b\ne\tilde b$, and the case $b=\tilde b$ is Proposition~\ref{same}. No property special to Kneser's tetration is needed in either part.

\section{Facts used about Kneser's function}\label{facts}
Theorems~\ref{A}, \ref{Dthm}, \ref{Ethm} and~\ref{Fthm} do not use this section. For Theorems~\ref{B} and~\ref{Cthm} we need some facts from \cite{K}, a preprint that has not been peer reviewed. Fix $b>\eta$ and write $\lambda=\ln b$, $f(z)=b^z$ and $g_b(z)=\Log z/\lambda$, with the principal logarithm. Let $L=a_b+iv_b$ be the fixed point of $g_b$ in the upper half-plane, and put $q_b=|L|$ and $\theta=\arg L\in(0,\pi)$. Let
\[Q_b=\{\Re z\ge a_b,\ |z|\le q_b\}\setminus\{L,\bar L\},\qquad \Omega_b=Q_b^\circ,\]
let $\gamma$ be the open vertical edge of $Q_b$ and let $\Gamma=f(\gamma)$ be its open circular edge.
\begin{enumerate}[label=(F\arabic*),leftmargin=*]
\item\label{F1} \cite[Theorem A, Proposition 3.1]{K} $A_b$ is holomorphic on $\Omega_b$. Each point $z_0\in\gamma\cup\Gamma$ has a neighborhood $V$ and a holomorphic function on $V$ that equals $A_b$ on $V\cap Q_b$. Moreover $A_b(f(z))=A_b(z)+1$ on $\gamma$, and $A_b$ is injective on $Q_b$. Every function on $Q_b$ with these properties is $A_b+C$ with $C\in\C$.
\item\label{F2} \cite[\S7.2]{K} $A_b$ is real on $[a_b,q_b]$. Its continuation along $\R$ by the Abel equation is real analytic with positive derivative and maps $\R$ onto $(-2,\infty)$. Every real orbit reaches $[a_b,q_b]$ after finitely many steps of $f$ or $g_b$.
\item\label{F3} \cite[Theorem F]{K} $<$, $+$ and $\cdot$ on $\R_{>0}$ are definable without parameters in $(\R_{>0};\Tet)$.
\end{enumerate}
Theorem~\ref{B} uses only \ref{F3} and the real analyticity in \ref{F2}. Theorem~\ref{Cthm} uses all three.

\section{Existence of the periodic limit}\label{limit}
In this section $T_b$ and $T_c$ are real analytic tetrations to bases $b,c>\eta$. The convergence below is the phase law of \cite{J1,TKG}. We include a proof in the form needed later. It is parallel to Walker's proof of \cite[Lemma 1]{Wa}. Put $\kappa=\ln c/\ln b>0$ and $\kappa'=\log_b\kappa$, and define $h_n=\log_b^{\circ n}\circ\exp_c^{\circ n}$, so that
\[h_0(x)=x,\quad h_1(x)=\kappa x,\quad h_2(x)=\kappa x+\kappa',\qquad h_{n+1}(x)=\log_bh_n(c^x).\]
\begin{prop}\label{h}
There are $X\ge1$ and $K>0$ such that $h_n(x)$ is defined for $x\ge X$ and $n\geq2$, with
\begin{equation}\label{est}|h_n(x)-\kappa x-\kappa'|\le Kc^{-x}.\end{equation}
On $[X,\infty)$ the functions $h_n$ converge uniformly to a continuous function $h=h_{b,c}$, which also satisfies \eqref{est} and the equation $b^{h(x)}=h(c^x)$.
\end{prop}
\begin{proof}
Put $K=2(|\kappa'|+1)/\ln c$ and choose $X\geq1$ with $Kc^{-X}\le1$, $|\kappa'|+1\le\kappa c^X/2$ and $c^X\ln c\ge4$. For $y\ge c^X$ we then have
\begin{equation}\label{pos}\kappa y+\kappa'-1\ge\kappa y-(|\kappa'|+1)\ge\kappa y/2 .\end{equation}
Since $c>\eta$, we have $c^x>x$, so $x\ge X$ implies $c^x\ge X$. The case $n=2$ of \eqref{est} is trivial. Suppose that \eqref{est} holds for $n$. Then $h_n(c^x)=\kappa c^x+\kappa'+\epsilon$ with $|\epsilon|\le1$, and \eqref{pos} gives $h_n(c^x)\ge\kappa c^x/2>0$. Thus $h_{n+1}(x)$ is defined and
\[h_{n+1}(x)=\kappa x+\kappa'+\frac1{\ln b}\ln\Bigl(1+\frac{\kappa'+\epsilon}{\kappa c^x}\Bigr).\]
The fraction has modulus at most $\frac12$, and $|\ln(1+s)|\le2|s|$ for $|s|\le\frac12$. The last term is therefore at most $2(|\kappa'|+1)c^{-x}/(\kappa\ln b)=Kc^{-x}$, which is \eqref{est} for $n+1$.

For $n\ge3$ the arguments of both logarithms below are at least $\kappa c^X/2$, so the mean value theorem gives
\[|h_{n+1}(x)-h_n(x)|\le\frac{2}{\kappa c^X\ln b}|h_n(c^x)-h_{n-1}(c^x)|\le\tfrac12\sup_{[X,\infty)}|h_n-h_{n-1}|,\]
because $\kappa c^X\ln b=c^X\ln c\ge4$. As $h_3-h_2$ is bounded, the convergence is uniform. The remaining claims follow on letting $n\to\infty$.
\end{proof}
\begin{lem}\label{slow}
Let $0<u_0<u_1$. Then $A_b(ux)-A_b(x)\to0$ as $x\to\infty$, uniformly for $u\in[u_0,u_1]$.
\end{lem}
\begin{proof}
Differentiating $A_b(x)=A_b(\log_bx)+1$ gives $A_b'(x)=A_b'(\log_bx)/(x\ln b)$ for $x>0$. Choose $x_1>1$ with $x_1\ln b\ge1$ and let $M_1$ be the maximum of $A_b'$ on $[\log_bx_1,x_1]$. If $x>x_1$, repeated application of $\log_b$ reaches this interval after finitely many steps, and $A_b'(x)\le A_b'(\log_bx)$ at each step. Hence $A_b'\le M_1$ on $[\log_bx_1,\infty)$, and so $A_b'(x)\le M_1/(x\ln b)$ for $x\ge x_1$. If also $\log_bx\ge x_1$, applying this bound at $\log_bx$ gives
\[0<A_b'(x)\le\frac{M_1}{x\ln b\cdot\log_bx\cdot\ln b}=\frac{M_1}{\ln b}\cdot\frac{1}{x\ln x}.\]
Now let $x$ be so large that $\log_b(\min(1,u_0)x)\ge x_1$. This threshold depends only on $b$, $x_1$ and $u_0$. For $u\in[u_0,u_1]$ the last bound then holds on the whole interval between $x$ and $ux$, and integration yields
\[|A_b(ux)-A_b(x)|\le\frac{M_1}{\ln b}\,|\ln\ln(ux)-\ln\ln x|,\]
which tends to zero uniformly for $u\in[u_0,u_1]$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{A}, existence of $P_{b,c}$]
Let $t\ge t_0:=A_c(X)$ and $x=T_c(t)$, so that $\exp_c^{\circ n}(x)=T_c(t+n)$. For $0\le j\le n-1$ the intermediate value $\log_b^{\circ j}\exp_c^{\circ n}(x)=h_j(\exp_c^{\circ(n-j)}(x))$ is positive. This is clear for $j\leq1$, and for $j\ge2$ it follows from \eqref{est} and \eqref{pos}, because the argument of $h_j$ is at least $c^X$. We may therefore apply $A_b(\log_by)=A_b(y)-1$ successively $n$ times and obtain
\begin{equation}\label{DAh}A_b(h_n(x))=A_b(T_c(t+n))-n=D_{b,c}(t+n)+t.\end{equation}
Since $h_n(x)\to h(x)$ and $A_b$ is continuous, the limit
\begin{equation}\label{Pdef}P_{b,c}(t):=\lim_{n\to\infty}D_{b,c}(t+n)=A_b(h(T_c(t)))-t\qquad(t\ge t_0)\end{equation}
exists. It is continuous by the second expression and $1$-periodic by the first. Extend it periodically to $\R$. By \eqref{est}, $u(x):=h(x)/x\to\kappa$, so $u(x)\in[\kappa/2,2\kappa]$ for large $x$. Lemma~\ref{slow} now gives $D_{b,c}(t)-P_{b,c}(t)=A_b(x)-A_b(u(x)x)\to0$.
\end{proof}

\section{Nowhere analyticity}\label{nowhere}
The following theorem extends a result of \cite[p.~11]{TKG}, which is formulated there for the change of base. We state it for a general pair $p\ne q$. The proof is that of \cite{TKG}, with the estimates spelled out, except for the last step. There the contradiction comes from a periodic point in a small disk, which exists because the Julia set of the relevant exponential map is the whole plane. We use instead a point whose orbit ends at a fixed point. This construction works for every real $p$. According to \cite{TKG}, the use of the two-constants theorem there was suggested by work of Cui, Huang and Wang on hairs of exponential maps \cite[\S3]{CHW}.
\begin{thm}\label{na}
Let $p,q\in\R$ with $p\ne q$, and put $f(w)=e^w+p$ and $g(w)=e^w+q$. Let $R\in\R$ be such that $f(u)>u$ for all $u\ge R$. If $p>-1$, every $R$ has this property. Let $H:[R,\infty)\to\R$ be a function with
\begin{equation}\label{conj}H(f(u))=g(H(u)),\qquad |H(u)-u|\le Ke^{-u}\qquad(u\ge R).\end{equation}
Then $H$ is real analytic at no point of $(R,\infty)$.
\end{thm}
\begin{proof}
The minimum of $e^u+p-u$ on $\R$ is $1+p$, which proves the remark on $p>-1$. The map $f$ sends $[R,\infty)$ into itself and has no fixed point there, so $f^{\circ n}(u)\to\infty$ for $u\ge R$. Suppose that $H$ is real analytic at some point $u_0>R$. For $y$ near $f(u_0)$ we have $H(y)=g(H(\ln(y-p)))$, so $H$ is real analytic at $f(u_0)$. Repeating this, we may assume that $u_0$ is as large as we wish.

\emph{Setting.} Put $C=|p|+|q|+2$, $B(t)=e^t+C$ and $M=u_0+2$. Choose $r\in(0,1)$ such that $H$ extends holomorphically to a neighborhood of the closed disk $\mathcal D$ of radius $r$ about $u_0$ and $|z|<M$, $|H(z)|<M$ on $\mathcal D$. This is possible for large $u_0$ because $|H(u_0)-u_0|\le Ke^{-u_0}$. Enlarge $K$ to at least $1$ if necessary. Let $I=[a,2u_0-a]$ with $a=u_0-r/2$, and take $u_0$ so large that also $a>R$ and $f(a)>M+1$. For $n\ge0$ the function
\[E_n(z)=g^{\circ n}(H(z))-f^{\circ n}(z)\]
is holomorphic on $\mathcal D$.

\emph{Two bounds.} On $I$, \eqref{conj} gives $E_n(u)=H(f^{\circ n}(u))-f^{\circ n}(u)$, so
\begin{equation}\label{flat}|E_n(u)|\le K\exp(-f^{\circ n}(u))\le K\exp(-f^{\circ n}(a)).\end{equation}
On $\mathcal D$, the inequalities $|f(w)|,|g(w)|\le B(|w|)$ give $|E_n(z)|\le2B^{\circ n}(M)$. We claim that
\begin{equation}\label{gap}\ln\bigl(2B^{\circ n}(M)\bigr)=o\bigl(f^{\circ n}(a)\bigr)\qquad(n\to\infty).\end{equation}
Let $a_j=f^{\circ(j+1)}(a)$ and $b_j=B^{\circ j}(M)$. Then $a_0-b_0>1$, and if $a_j-b_j>1$, then
\[a_{j+1}-b_{j+1}=e^{b_j}(e^{a_j-b_j}-1)+p-C\ge e^{b_j}+p-C,\]
which exceeds $1$ when $u_0$ is large, since $b_j\ge M$. As $b_j\to\infty$, also $a_j-b_j\to\infty$, and therefore $b_{j+1}/a_{j+1}\to0$. Finally $\ln(2b_{j+1})=b_j+O(1)=o(a_j)$, which is \eqref{gap} with $n=j+1$.

\emph{Propagation.} Let $z$ be an interior point of $\mathcal D$ outside $I$, and let $\omega>0$ be the harmonic measure of $I$ at $z$ in the slit disk $\mathcal D^\circ\setminus I$. The two-constants theorem for the subharmonic function $\ln|E_n|$, with \eqref{flat} and \eqref{gap}, gives
\[\ln|E_n(z)|\le\omega\bigl(\ln K-f^{\circ n}(a)\bigr)+(1-\omega)\ln\bigl(2B^{\circ n}(M)\bigr)\to-\infty .\]
So $E_n(z)\to0$ for every such $z$.

\emph{A point with bounded orbit.} The map $f$ has a fixed point $\zeta\in\C$. Otherwise, the entire function $e^z+p-z$ would be zero-free and of order one. By Hadamard's factorization theorem, it would then have the form $e^{\alpha z+\beta}$ for some $\alpha,\beta\in\C$. Two differentiations would give $e^z=\alpha^2e^{\alpha z+\beta}$, so $\alpha=1$ and $e^\beta=1$, and then $z=p$ for all $z$, which is absurd.

Put $x_k=f^{\circ k}(u_0)$ and $L(w)=\Log(w-p)$, so that $f\circ L=\mathrm{id}$ and $L(x_k)=x_{k-1}$ for $k\ge1$. For each $l\in\Z$ put $\omega_l=\zeta+2\pi il$. By periodicity of the exponential and the choice of $\zeta$, we obtain $f(\omega_l)=f(\zeta)=\zeta$. For each $n$ choose $l$ with $|2\pi l-e^{x_n}|\le\pi$, and put $y_n=L(\omega_l)$. Then $\omega_l-p=ie^{x_n}+O(1)=ie^{x_n}(1+O(e^{-x_n}))$, so
\[y_n=x_n+\tfrac{i\pi}{2}+O(e^{-x_n}),\qquad f^{\circ 2}(y_n)=f(\omega_l)=\zeta.\]
We pull $y_n$ back along the orbit of $u_0$. Let $S_k=\{\Re w\ge x_k-1\}$ and let $u_0\ge2$. For $k\ge1$ and $w\in S_k$ we have $|w-p|\ge x_k-1-p=e^{x_{k-1}}-1\ge\tfrac12e^{x_{k-1}}$. Hence $\Re L(w)=\ln|w-p|\ge x_{k-1}-1$ and $|L'(w)|=|w-p|^{-1}\le\tfrac12$. So $L$ maps the convex set $S_k$ into $S_{k-1}$ and contracts distances by the factor $\tfrac12$ at least. For large $n$ we have $y_n\in S_n$ and $|y_n-x_n|\le2$. Therefore $z_n=L^{\circ n}(y_n)$ is defined and
\[|z_n-u_0|\le2^{-n}|y_n-x_n|\le2^{1-n},\qquad f^{\circ n}(z_n)=y_n,\qquad f^{\circ(n+2)}(z_n)=\zeta.\]
Moreover $z_n$ is not real, because $f$ maps $\R$ to $\R$ and $y_n$ is not real.

\emph{Contradiction.} Fix $n$ so large that $z_*:=z_n$ lies in $\mathcal D^\circ$. It is not in $I$, so $E_j(z_*)\to0$ as $j\to\infty$. For $j\ge n+2$ we have $f^{\circ j}(z_*)=\zeta$. Hence $w_j=g^{\circ j}(H(z_*))\to\zeta$, and also $g(w_j)=w_{j+1}\to\zeta$. By continuity $g(\zeta)=\zeta=f(\zeta)$, which is impossible because $g-f=q-p\ne0$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{A}, conclusion]
Let $b\ne c$, and suppose that $P_{b,c}$ is real analytic at some point. By periodicity it is real analytic at some $t_1>t_0$ as large as we wish. By \eqref{Pdef}, $h(x)=T_b(A_c(x)+P_{b,c}(A_c(x)))$ is then real analytic at $T_c(t_1)$.

For $a>\eta$ let $\tau_a(x)=x\ln a+\ln\ln a$. Then $\tau_a(a^x)=e^{\tau_a(x)}+\ln\ln a$. Put $p=\ln\ln c$, $q=\ln\ln b$ and $H=\tau_b\circ h\circ\tau_c^{-1}$. Here $p\ne q$ and $p>-1$, so we may take $R$ large enough that $H$ is defined on $[R,\infty)$. The equation $h(c^x)=b^{h(x)}$ becomes $H\circ f=g\circ H$. From $\kappa\ln b=\ln c$ and $\kappa'\ln b=\ln\kappa=\ln\ln c-\ln\ln b$ we obtain $\tau_b(\kappa x+\kappa')=\tau_c(x)$, so \eqref{est} gives $|H(u)-u|\le K\ln b\cdot c^{-x}=O(e^{-u})$ with $u=\tau_c(x)$. Theorem~\ref{na} applies, and $H$ is real analytic at no point. Since $\tau_b$ and $\tau_c$ are affine, neither is $h$, which is a contradiction.
\end{proof}
\begin{cor}\label{cross}
Let $b\neq c$ and $\min P_{b,c}<C<\max P_{b,c}$. Then $T_c(t)-T_b(t+C)$ changes sign infinitely often as $t\to\infty$.
\end{cor}
\begin{proof}
Since $A_b$ is strictly increasing, the sign is that of $D_{b,c}(t)-C$, and $D_{b,c}-P_{b,c}\to0$.
\end{proof}
Such crossings were described on the Tetration Forum in 2010, with the remark that no progress had been made on a proof \cite[post 41]{TF}. That Kneser's $T_b$ and $T_c$ lie in no common Hardy field is the theorem of \cite{PC}. Corollary~\ref{cross} gives the same conclusion for $T_c$ and $T_b(\,\cdot+C)$, because elements of a Hardy field have eventually constant sign.
\begin{rem}\label{contrem}
Real analyticity of both functions is essential in Theorem~\ref{A}. For a given real analytic $T_b$ and $c\ne b$ the formula $\widehat A_c(x)=\lim_n(A_b(\exp_c^{\circ n}(x))-n)$ defines a continuous solution of the Abel equation to base $c$ on $\R$, and $A_b(x)-\widehat A_c(x)\to0$ as $x\to\infty$. Put $k=\widehat A_c(1)$ and let $\widetilde A_c=\widehat A_c-k$ be the normalized solution. We have $\widehat A_c(x)=A_b(h(x))$ for all sufficiently large $x$. By the proof above, neither $\widehat A_c$ nor $\widetilde A_c$ is real analytic at any sufficiently large point.

The function $\widetilde A_c$ is the inverse of a continuous increasing tetration $\widetilde T_c:(-2,\infty)\to\R$ to base $c$, whose drift $A_b(\widetilde T_c(t))-t$ tends to the constant $k$. To see this, note first that $h$ is nondecreasing, as a limit of increasing functions. Suppose that $h(x)=h(y)$ with $X\le x<y$, and put $x_n=\exp_c^{\circ n}(x)$ and $y_n=\exp_c^{\circ n}(y)$. The equation $h(c^u)=b^{h(u)}$ gives $h(x_n)=h(y_n)$ for all $n$, so $y_n-x_n\to0$ by \eqref{est}. But the derivative $c^u\ln c$ of $c^u$ is at least $2$ for large $u$, so $y_n-x_n$ eventually at least doubles at each step, a contradiction. Hence $h$ is strictly increasing, and by the Abel equation so is $\widetilde A_c$ on $\R$. Finally $\widetilde A_c(1)=0$ and $\widetilde A_c(0)=-1$, so $\widetilde A_c(x)=\widetilde A_c(c^x)-1$ tends to $-2$ as $x\to-\infty$ and to $\infty$ as $x\to\infty$.
\end{rem}

\section{Walker's generalized logarithm}\label{walker}
We recall the construction in \cite[\S\S2--3]{Wa}. Put $l(z)=\Log(1+z)$. On $\R$ the increasing limit
\[h_W(x)=\lim_{n\to\infty}l^{\circ n}(\exp^{\circ n}(x))\]
exists, is continuous, and satisfies \cite[Lemmas 1 and 2]{Wa}
\begin{equation}\label{W}x<h_W(x)<x+e^{-x},\qquad h_W(e^x)=e^{h_W(x)}-1 .\end{equation}
On $\Omega=\C\setminus(-\infty,0]$ the limit
\begin{equation}\label{gdef}g(z)=\lim_{n\to\infty}\Bigl(n-\tfrac13\ln n-\frac{2}{l^{\circ n}(z)}\Bigr)\end{equation}
exists locally uniformly and satisfies $g(l(z))=g(z)-1$. Walker's generalized logarithm is $G=g\circ h_W$. Here $h_W>0$ on all of $\R$, so that $G$ is defined: by \eqref{W}, $h_W(e^x)>e^x>0$ and $h_W(x)=\ln(1+h_W(e^x))>0$. Also by \eqref{W}, $G(e^x)=G(x)+1$ on $\R$. He proves that $h_W$ is infinitely differentiable, and remarks that it is not clear whether $h_W$ can be continued analytically off the real axis. Theorem~\ref{Ethm} shows that it cannot, at any point.

The convergence in \eqref{gdef} is standard \cite[\S3]{Wa}. We include a proof for completeness. If $z\in\Omega$, then $1+z\notin(-\infty,1]$, so $l(z)$ is defined and lies in $\Omega$. The iterates $l^{\circ n}$ omit $(-\infty,0]$ and hence form a normal family on $\Omega$. On $(0,\infty)$ they decrease to $0$, so they tend to $0$ locally uniformly on $\Omega$. Put $\omega_n=2/l^{\circ n}(z)$. The expansion $2/l(z)=2/z+1-z/6+O(z^2)$ at $0$ gives
\begin{equation}\label{omega}\omega_{n+1}=\omega_n+1-\frac{1}{3\omega_n}+O(|\omega_n|^{-2}),\end{equation}
and $|\omega_n|\to\infty$ locally uniformly. Hence $\omega_{n+1}-\omega_n\to1$ and $\omega_n/n\to1$. Inserting this in \eqref{omega} gives first $\omega_n=n+O(\ln n)$, and then
\[\omega_{n+1}-\omega_n-1+\frac1{3n}=O\Bigl(\frac{\ln n}{n^2}\Bigr)\]
locally uniformly. So $n-\frac13\ln n-\omega_n$ converges locally uniformly. Replacing $z$ by $l(z)$ shifts $n$ by one, which gives $g(l(z))=g(z)-1$.
\begin{lem}\label{guniv}
$g$ is univalent on $\Omega$, real on $(0,\infty)$, and $g'>0$ there.
\end{lem}
\begin{proof}
As $l$ is an injective map from $\Omega$ to itself, each function in \eqref{gdef} is univalent on $\Omega$. The equation $g\circ l=g-1$ shows that $g$ is not constant, so $g$ is univalent by Hurwitz's theorem. The approximants are real and increasing on $(0,\infty)$. Hence $g'\ge0$ there, and univalence excludes zeros of $g'$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{Ethm}]
By \eqref{W}, $H=h_W$ satisfies \eqref{conj} on $[0,\infty)$ with $p=0$, $q=-1$ and $K=1$. Theorem~\ref{na} shows that $h_W$ is real analytic at no point of $(0,\infty)$. If it were real analytic at some $x\le0$, then $h_W(y)=e^{h_W(\ln y)}-1$ would be real analytic at $y=e^x>0$, a contradiction.

By Lemma~\ref{guniv}, $g$ has a real analytic inverse near each point of $g((0,\infty))$. If $G$ were real analytic at $x$, then so would be $h_W=g^{-1}\circ G$. Hence $G$ is real analytic at no point, and it cannot differ from a real analytic function by a constant.
\end{proof}
For any $A$ as in the theorem, with inverse $T$, the function $p(t)=G(T(t))-t$ has period one, because $G$ and $A$ satisfy the same Abel equation. It is continuous, and $G=A+p\circ A$. So $p$ is real analytic at no point either.

\section{Defining the integers}\label{int}
\begin{lem}\label{group}
Let $E:(t_0,\infty)\to\R$ be a function such that $E(t)-t-P(t)\to0$ as $t\to\infty$, where $P$ is continuous, $1$-periodic and not constant. Then
\[G^+=\{r>0:\ E(t+r)-E(t)\to r\ \text{ as }t\to\infty\}\]
equals $\frac1m\Z_{>0}$ for some integer $m\ge1$.
\end{lem}
\begin{proof}
For fixed $r>0$ the difference between $E(t+r)-E(t)-r$ and $P(t+r)-P(t)$ tends to zero. So $r\in G^+$ if and only if $P(t+r)-P(t)\to0$. In that case, for each $s\in\R$, periodicity gives $P(s+r)-P(s)=\lim_n(P(s+n+r)-P(s+n))=0$. Hence $G^+$ is the positive part of the group $\Lambda$ of periods of $P$. This group is closed because $P$ is continuous, contains $1$, and is not $\R$ because $P$ is not constant. A closed subgroup of $\R$ is $\{0\}$, $\R$ or $p_0\Z$ with $p_0>0$. Thus $\Lambda=p_0\Z$, and $1\in p_0\Z$ gives $p_0=1/m$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{B}]
By \ref{F3} we may use $<$, $+$ and $\cdot$ on $\R_{>0}$. The set $B=(\eta,\infty)$ is defined by $\exists t\,\exists y\,\Tet(b,t,y)$. For $b,c\in B$ and $t>0$ we have $T_c(t)>1$, so $E(t)=A_b(T_c(t))>0$ can be read from $\Tet$. With all variables ranging over $\R_{>0}$, let
\begin{align*}
\mathrm{Per}(b,c,r)&:\ \forall\varepsilon\,\exists t_1\,\forall t>t_1\ \bigl(E(t+r)<E(t)+r+\varepsilon\ \wedge\ E(t)+r<E(t+r)+\varepsilon\bigr),\\
\mathrm{Int}(x)&:\ \exists b,c\in B\ \exists p\ \bigl(b\ne c\wedge\mathrm{Per}(b,c,p)\wedge\forall r\,(\mathrm{Per}(b,c,r)\to p\le r)\wedge\mathrm{Per}(b,c,x\cdot p)\bigr).
\end{align*}
By Theorem~\ref{A} and Lemma~\ref{group}, whenever $b\ne c$ the set $\{r:\mathrm{Per}(b,c,r)\}$ is $\frac1m\Z_{>0}$ for some $m$ that may depend on $b$ and $c$. Its least element is $p=1/m$, and $\mathrm{Per}(b,c,x\cdot p)$ holds exactly when $x\in\Z_{>0}$. So $\mathrm{Int}$ defines $\Z_{>0}$. The structure $(\Z_{>0};+,\cdot)$ is then definable, which makes the theory undecidable.
\end{proof}
\begin{proof}[Proof of Theorem \ref{Dthm}]
The element $0$ is defined by $x+x=x$, and $1=T_c(0)$. Exchanging the coordinates in the graph of $T_c$ gives $A_c$. For $y\in\R$ we have $A_c(y)+1>-1$, so
\begin{equation}\label{cexp}c^y=T_c(A_c(y)+1)\end{equation}
defines the exponential function on all of $\R$. Its range is $(0,\infty)$, so
\begin{equation}\label{order}x<y\iff\exists u\ (x+c^u=y)\end{equation}
defines the order. We also obtain $\log_c$ on $(0,\infty)$. For $x,y>0$ put $xy=c^{\log_cx+\log_cy}$, and extend multiplication to $\R$ by the usual sign rules. The condition defining $G^+$ for $E=A_b\circ T_c$ uses only $<$, $+$, $T_b$ and $T_c$. By Lemma~\ref{group} it has a least element $p$, and $\Z=\{x:xp\in G^+\cup\{0\}\cup(-G^+)\}$.
\end{proof}
\begin{cor}\label{omin}
Let $\mathcal M$ be an o-minimal expansion of the ordered field $\R$. Real analytic tetrations to two distinct bases in $(\eta,\infty)$ are not both definable in $\mathcal M$, even with parameters.
\end{cor}
For Kneser's tetrations this is also a consequence of \cite{PC}, as explained in the introduction. The corollary also follows from \cite[Corollary 8.4]{CKP} by the change of variable in the proof of Theorem~\ref{Fthm}. That result excludes a common o-minimal expansion, but it does not address the definability of $\Z$. The mechanism is not limited to changing the base of an exponential.
\begin{cor}\label{Wdef}
Let $T_e$ be a real analytic tetration to base $e$ and let $g$ be the function \eqref{gdef} on $(0,\infty)$. Then the order, multiplication and $\Z$ are definable without parameters in $(\R;+,T_e,g)$.
\end{cor}
\begin{proof}
The order and multiplication are obtained from $T_e$ as in the proof of Theorem~\ref{Dthm}. Let $E(t)=g(T_e(t))$, and let $p(t)=G(T_e(t))-t$, extended periodically to $\R$. By Section~\ref{walker} it is continuous, $1$-periodic and not constant. With $x=T_e(t)$ we have $E(t)-t-p(t)=g(x)-g(h_W(x))$. Differentiating $g(x)=g(l(x))+1$ gives $g'(x)=g'(l(x))/(1+x)\le g'(l(x))$. Iterating $l$ from $x\ge1$ reaches $[l(1),1]$, so $g'$ is bounded on $[1,\infty)$. By \eqref{W}, $g(x)-g(h_W(x))\to0$. Lemma~\ref{group} applies, and we conclude as in the proof of Theorem~\ref{Dthm}.
\end{proof}

The base need not change at all.
\begin{prop}\label{same}
Let $T\ne\widetilde T$ be real analytic tetrations to the same base $b>\eta$. Then the order, multiplication and $\Z$ are definable without parameters in $(\R;+,T,\widetilde T)$.
\end{prop}
\begin{proof}
The order and multiplication are obtained from $T$ as in the proof of Theorem~\ref{Dthm}. Let $A$ be the inverse of $T$, and put $E=A\circ\widetilde T$ and $P(t)=E(t)-t$ on $(-2,\infty)$. Both tetrations satisfy \eqref{abel} with the same base, so $P(t+1)=P(t)$, and $P$ extends to a continuous $1$-periodic function on $\R$. We have $P(0)=A(1)=0$. If $P$ were constant, it would vanish, and then $\widetilde T=T$. So $P$ is not constant. Lemma~\ref{group} applies to $E$, and we conclude as in the proof of Theorem~\ref{Dthm}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{Fthm}]
Part (ii) is Theorem~\ref{Dthm} or Proposition~\ref{same}. For (i), let $A$ be the inverse of $T$, and put $\tau(x)=x\ln b+\ln\ln b$ and $c=-\ln\ln b$. Since $b>e^{1/e}$, we have $\ln\ln b>-1$, that is, $c<1$. Moreover
\[\tau(b^x)=b^x\ln b+\ln\ln b=e^{\tau(x)}-c.\]
Hence $B=A\circ\tau^{-1}$ is real analytic on $\R$ with $B'>0$ and $B(e^x-c)=B(x)+1$. By \cite[Theorem 1.1]{CKP} the structure $(\R_{\rm an},B|_{[1,\infty)})$ is o-minimal, and by \cite[Corollary 1.2]{CKP} it defines $B$ on all of $\R$, because $c<1$. It therefore defines $A=B\circ\tau$ and its inverse $T$. So $(\R_{\rm an},T)$ is o-minimal, and so is its reduct $(\R;+,\cdot,T)$.
\end{proof}
\begin{rem}
The same contrast occurs in Corollary~\ref{Wdef}. The function $g$ of \eqref{gdef} is real analytic on $(0,\infty)$ with $g'>0$ by Lemma~\ref{guniv}, and $g(e^x-1)=g(x)+1$ there. So \cite[Theorem 1.1]{CKP} with $c=1$ shows that $(\R;+,\cdot,g|_{[1,\infty)})$ is o-minimal, and by Theorem~\ref{Fthm} so is $(\R;+,\cdot,T_e)$. The proof of Corollary~\ref{Wdef} uses $g$ only at large arguments, so $(\R;+,T_e,g|_{[1,\infty)})$ already defines $\Z$.
\end{rem}
Over the real field the argument applies to arbitrary pairs of Abel functions of this type.
\begin{thm}[Pairs of Abel functions on half-lines]\label{pair}
Let $p,q\in\R$ and put $E_r(x)=e^x-r$. Let $I,J\subseteq\R$ be open intervals that are unbounded above, possibly all of $\R$, with $E_p(I)\subseteq I$ and $E_q(J)\subseteq J$. Let $A:I\to\R$ and $B:J\to\R$ be real analytic functions with positive derivatives satisfying
\[A(E_p(x))=A(x)+1\quad(x\in I),\qquad B(E_q(x))=B(x)+1\quad(x\in J).\]
Unless $p=q$ and $A-B$ is constant on some common right half-line, the structure $(\R;+,\cdot,A,B)$ defines $\Z$ without parameters. Here the two partial functions are given by their graphs.

Moreover, there is a continuous $1$-periodic function $P:\R\to\R$ with $A(B^{-1}(t))-t-P(t)\to0$ as $t\to\infty$, and if $p\ne q$, then $P$ is real analytic at no point.
\end{thm}
\begin{proof}
\emph{Bounds for $A'$.} Choose $X\in I$ with $X\ge1$ so large that $E_p(x)\ge x+1$, $E_p(x)\ge2x^2$ and $e^x\le2E_p(x)$ for $x\ge X$. For $y\ge E_p(X)$ put $L_p(y)=\ln(y+p)$. Then $X\le L_p(y)\le y-1$ and
\[ A'(y)=\frac{A'(L_p(y))}{y+p}.\]
Since $y+p=e^{L_p(y)}\ge1$, iteration bounds $A'$ on $[X,\infty)$ by its maximum on $[X,E_p(X)]$. Applying the identity once more gives $A'(y)=O(1/y)$. In the other direction, $y+p\le2y$ and $y\ge2L_p(y)^2$ give $y^2A'(y)\ge\tfrac y2 A'(L_p(y))\ge L_p(y)^2A'(L_p(y))$. By iteration there is $c_0>0$ with
\begin{equation}\label{lower}A'(y)\ge c_0 y^{-2}\qquad(y\ge X).\end{equation}

\emph{The periodic limit.} The functions $A$ and $B$ are unbounded above, as is seen by iterating their Abel equations from a sufficiently large point. For all large $t$ define
\[x(t)=B^{-1}(t),\qquad F(t)=A(x(t)),\qquad D(t)=F(t)-t.\]
Then $x(t)\to\infty$, and $x(t+1)=E_q(x(t))\ge x(t)+1$ eventually. Writing $x=x(t)$, we obtain
\begin{equation}\label{inc}D(t+1)-D(t)=A(e^x-q)-A(e^x-p)=O(e^{-x}).\end{equation}
Indeed, the two arguments differ by a fixed amount and both are asymptotic to $e^x$, so the estimate follows from the mean value theorem. For all large $t$ and all integers $n\ge0$ we have $x(t+n)\ge x(t)+n$. So the increments of $D(t+n)$ are bounded by $Ce^{-x(t)}e^{-n}$ with $C$ independent of $t$ and $n$. The limit $P(t)=\lim_{n\to\infty}D(t+n)$ therefore exists uniformly on a right half-line. It is continuous and $1$-periodic there, and $D(t)-P(t)=O(e^{-x(t)})$. Extend $P$ periodically to $\R$.

\emph{The case $p=q$.} Here \eqref{inc} gives $D(t+1)=D(t)$ for all large $t$, so $D=P$ on a right half-line. If $P$ were equal to a constant $C$, then $A(x)-B(x)=D(B(x))=C$ for all large $x$. This is excluded in the first part of the theorem.

\emph{The case $p\ne q$.} For large $x$ put
\[H(x)=A^{-1}\bigl(B(x)+P(B(x))\bigr),\qquad \delta(x)=H(x)-x.\]
Since $P$ has period one, $A(H(E_q(x)))=B(x)+1+P(B(x))=A(E_p(H(x)))$, so $H\circ E_q=E_p\circ H$. From $A(x)=B(x)+D(B(x))$ we get
\[A(H(x))-A(x)=P(B(x))-D(B(x))=O(e^{-x}).\]
If $|\delta(x)|\ge1$, then \eqref{lower} shows that this difference is at least $c_0(x+1)^{-2}$ in absolute value, which is impossible for large $x$. So $|\delta(x)|<1$ for all large $x$. The equation $H\circ E_q=E_p\circ H$ reads
\[e^x\bigl(e^{\delta(x)}-1\bigr)=\delta(E_q(x))+p-q,\]
and its right side is bounded, so $|\delta(x)|\le Ke^{-x}$ for some $K$ and all large $x$. Hence $H$ satisfies \eqref{conj} on some half-line with $f=E_q$ and $g=E_p$, that is, with $-q$ and $-p$ in place of $p$ and $q$. By Theorem~\ref{na}, $H$ is real analytic at no large point. If $P$ were real analytic at some point, then by periodicity it would be so at some point $B(x)$ with $x$ as large as we wish, and $H$ would be real analytic at $x$. So $P$ is real analytic at no point. In particular, it is not constant.

\emph{Definition of $\Z$.} Unless $p=q$ and $A-B$ is constant on a right half-line, $P$ is not constant. By Lemma~\ref{group} the set
\[G^+=\{r>0:F(t+r)-F(t)\to r\text{ as }t\to\infty\}\]
is $\tfrac1m\Z_{>0}$ for some integer $m\ge1$. The order is definable in the field $\R$, and the graph of $F$ on its natural domain is definable from the graphs of $A$ and $B$. So $G^+$ and $a=\min G^+$ are definable without parameters, and $\Z=\{z\in\R:az\in G^+\cup\{0\}\cup(-G^+)\}$. Neither the endpoints of the intervals nor $p$ and $q$ need to be named.
\end{proof}
For $p=0$ and $q=1$ this contains Corollary~\ref{Wdef} over the real field. Tetrations to bases $b>\eta$ correspond to parameters less than $1$ by the affine change of variable in the proof of Theorem~\ref{Fthm}. The proof also shows the following. The difference $A(x)-B(x)=D(B(x))$ is bounded for large $x$. If it has a limit as $x\to\infty$, then $P$ is constant, so $p=q$, and $A-B$ is constant on a right half-line. This is \cite[Theorem 8.3]{CKP}, obtained here by a different argument.

\begin{rem}[A second way to define the integers]\label{discrete}
Hieronymi \cite[Theorem 1.8]{HD} shows that an expansion of the real field defines $\Z$ if it defines the closed discrete range of a strictly increasing sequence of positive reals with $a_{n+1}/a_n\to1$. In an expansion of the real field, suppose that $E$ in Lemma~\ref{group} is definable and real analytic on a right half-line. Choose a rational $c$ strictly between $\min P$ and $\max P$, and a positive integer $N$ in that half-line. Consider
\[S=\{t\ge N:E(t)-t=c\}.\]
Choose $u,v\in(0,1)$ with $P(u)<c<P(v)$. For every sufficiently large integer $n$, the function $E(t)-t-c$ has opposite signs at $n+u$ and $n+v$. Thus $S$ meets every such interval $(n,n+1)$. The same sign change rules out an identically zero function, so analyticity makes $S$ closed and discrete. Its increasing enumeration satisfies $0<a_{n+1}-a_n\le2$ eventually, giving the required ratio. Only $S$, not its enumeration or $P$, needs to be definable.

Even if a formula $\varphi(x,y)$ defines $\Z$ only for some choice of parameters $y$, we can quantify over all $y$ for which the fibre is an additive subgroup with least positive element $1$. This condition is first-order, and in $\R$ every such subgroup equals $\Z$ by the Archimedean property. Indeed, subtracting $\lfloor x\rfloor$ from any member $x$ of the subgroup leaves a member in $[0,1)$, necessarily zero. This argument uses the floor function only outside the defining formula.

This applies to $A_b\circ T_c$ after the field operations have been recovered in Theorem~\ref{Dthm}, to the comparison in Proposition~\ref{same}, and to $F$ in Theorem~\ref{pair} when its limiting drift is nonconstant. For Theorem~\ref{B} one can take bases $2$ and $3$ and interpret the real field by differences of positive reals. The direct proof in Lemma~\ref{group} requires no regularity of $E$ and identifies the period group itself.
\end{rem}

\section{The exact strength of \texorpdfstring{$\Tet$}{Tet}}
We take $\N=\{0,1,2,\ldots\}$. Second-order arithmetic here means the standard two-sorted structure $(\N,\mathcal P(\N);+,\cdot,\in)$.
\begin{lem}\label{code}
The structure $(\R;+,\cdot,\Z)$ and second-order arithmetic interpret each other without parameters. The isomorphisms of $\R$ and of $\mathcal P(\N)$ with their images under the composed interpretations are also definable without parameters.
\end{lem}
\begin{proof}
In $(\R;+,\cdot,\Z)$ the order and $\N$ are definable, and hence so are all primitive recursive functions on $\N$, in particular $n\mapsto3^n$. Represent $S\subseteq\N$ by $r_S=\sum_{n\in S}3^{-n-1}$. For $r\in[0,1)$ the ternary digit $d_n(r)=\lfloor3^{n+1}r\rfloor-3\lfloor3^nr\rfloor$ is definable. The representatives are the $r$ with $d_n(r)\in\{0,1\}$ for all $n$, and $n\in S$ if and only if $d_n(r_S)=1$. No ambiguity arises, because expansions with digits $0$ and $1$ do not end in repeated $2$s.

Conversely, fix a computable enumeration $(q_n)$ of $\Q$ and represent $x\in\R$ by the cut $C_x=\{n:q_n<x\}$. The order, the field operations and $\Z$ become definable in second-order arithmetic. The composed maps $x\mapsto r_{C_x}$ and $S\mapsto C_{r_S}$ are definable by the same formulas.
\end{proof}
A pairing function lets a single set, or a single real, encode a sequence of complex numbers. Partial sums and limits of coded sequences are definable, and therefore so are $e^z$, $\Log z$ and $b^z$.
\begin{lem}\label{contcode}
Let $(\zeta_n)$ be a computable enumeration of $\Q(i)$. Suppose that a complex sequence $s=(s_n)$ satisfies
\begin{equation}\label{cont}
\forall z\in Q_b\ \exists w\in\C\ \forall\varepsilon>0\ \exists\delta>0\ \forall n\ \bigl(\zeta_n\in Q_b,\ |\zeta_n-z|<\delta\ \Rightarrow\ |s_n-w|<\varepsilon\bigr).
\end{equation}
Then $w$ is determined by $z$, the function $A^s(z)=w$ is continuous on $Q_b$, and $A^s(\zeta_n)=s_n$ whenever $\zeta_n\in Q_b$. Every continuous function on $Q_b$ arises in this way.
\end{lem}
\begin{proof}
$Q_b$ is a convex set with nonempty interior from which two points have been removed. So $Q_b\cap\Q(i)$ is dense in $Q_b$, and $w$ is unique. Taking $z=\zeta_n$ gives $|s_n-w|<\varepsilon$ for all $\varepsilon$, that is, $w=s_n$. Let $z,\varepsilon,\delta$ be as in \eqref{cont} and let $z'\in Q_b$ satisfy $|z'-z|<\delta$. Points $\zeta_n\in Q_b$ close to $z'$ satisfy $|\zeta_n-z|<\delta$, and passing to the limit gives $|A^s(z')-A^s(z)|\le\varepsilon$. For the last claim take $s_n=A(\zeta_n)$ if $\zeta_n\in Q_b$ and $s_n=0$ otherwise.
\end{proof}
Condition \eqref{cont} is pointwise. Uniform continuity could not be required, since $\Im A_b\to\pm\infty$ at the removed endpoints.
\begin{proof}[Proof of Theorem \ref{Cthm}]
If $S$ is definable in $(\R;+,\cdot,\Z)$, represent real numbers as differences of positive ones and use \ref{F3} and Theorem~\ref{B}.

For the converse, Lemma~\ref{code} reduces the claim to defining $\Tet$ in second-order arithmetic. Let $b>\eta$. The point $L$ is the unique solution of $b^L=L$ with $0<\Im L<\pi/\ln b$ \cite[(1.1)]{K}, so $a_b,q_b,Q_b,\Omega_b,\gamma$ and $\Gamma$ are definable from $b$. For a code $s$ satisfying \eqref{cont} and $A=A^s$, consider the following conditions.
\begin{enumerate}[label=(\alph*)]
\item $A$ is complex differentiable at each point of $\Omega_b$. For each $z_0\in\gamma\cup\Gamma$ there are $r,M>0$ and a complex sequence $(\alpha_n)$ with $|\alpha_n|r^n\le M$ such that $A(z)=\sum_n\alpha_n(z-z_0)^n$ for all $z\in Q_b$ with $|z-z_0|<r$.
\item $A(b^z)=A(z)+1$ for $z\in\gamma$.
\item $A$ is injective on $Q_b$.
\item $A(x)\in\R$ for $x\in[a_b,q_b]$.
\end{enumerate}
These conditions quantify only over points, real numbers and sequences of real numbers. The bound in (a) makes the series converge for $|z-z_0|<r$, so (a) says that $A$ is holomorphic on $\Omega_b$ and that each $z_0\in\gamma\cup\Gamma$ has a neighborhood on which $A$ has a holomorphic extension in the sense of \ref{F1}. This property is local at each $z_0$, and no compatibility between the disks at different points is needed. Thus (a)--(c) are precisely the properties in \ref{F1}. With \ref{F2} it follows that the solutions of (a)--(d) are exactly the functions $A_b+C$ with $C\in\R$.

Next we express the continuation to $\R$. The increasing function $f$ satisfies $f(a_b)=q_b$. So $f(x)<q_b$ for $x<a_b$, and $g_b(x)>a_b$ for $x>q_b$. An orbit that starts to the left of $[a_b,q_b]$ and moves by $f$ therefore cannot jump over this interval, and neither can one that starts to the right and moves by $g_b$. By \ref{F2} it enters the interval. Let $k\ge0$ be the first index with $x_k\in[a_b,q_b]$, and put $\widetilde A(x)=A(x_k)-k$ if $x<a_b$, $\widetilde A(x)=A(x)$ if $x\in[a_b,q_b]$, and $\widetilde A(x)=A(x_k)+k$ if $x>q_b$. This is well defined, and a finite orbit is coded by one real. The definitions match at the ends of the interval because $A(q_b)=A(a_b)+1$ by (b), so $\widetilde A$ is the continuation in \ref{F2}. Then $\widetilde A(x)-\widetilde A(1)=A_b(x)$ whatever the constant $C$. Consequently
\[\Tet(b,t,y)\iff b>\eta,\ t>0,\ y>0\ \text{ and }\ \exists s\ \bigl(\text{\eqref{cont}, (a)--(d) and }\widetilde{A^s}(y)-\widetilde{A^s}(1)=t\bigr),\]
which is a formula of second-order arithmetic.

The projective sets are exactly the sets definable with parameters in $(\R;+,\cdot,\Z)$ \cite[Exercise 37.6]{Ke}. Finally, all interpretations above are given by explicit formulas, so sentences can be translated computably in both directions.
\end{proof}
The theory of $\Tet$ is strictly more complex than the set of true sentences of first-order arithmetic, in the sense of Turing reducibility. The latter set is computable from the former by Theorem~\ref{B}. It is also definable in second-order arithmetic. If the theory of $\Tet$ were Turing reducible to it, then by Theorem~\ref{Cthm} the set of true sentences of second-order arithmetic would be definable in second-order arithmetic, contrary to Tarski's theorem.

\section{Numerical illustration}\label{num}
The computations in this section play no role in the proofs. They concern Kneser's functions. We solved the Abel equation on the two edges of $Q_b$ by least squares, after subtracting the logarithmic singularities at $L$ and $\bar L$ and approximating the remainder by a polynomial of degree 50 and then 70. Table~\ref{tab} lists data for $P_{b,c}$, computed from \eqref{Pdef} at 200 equally spaced points of one period. The arithmetic was double precision without rigorous error bounds.

The fit used the 1500 points $z_j=a_b+iv_b\tanh(6j/1501)/\tanh(6.0001)$, $1\le j\le1500$, on the upper half of $\gamma$, together with their images $b^{z_j}$. They cluster at $L$, and the last one has distance about $1.0\times10^{-7}v_b$ from it. The polynomial has real coefficients in an orthogonalized basis, and the real and imaginary parts of the equation have equal weight. The largest value of $|A_b(b^{z_j})-A_b(z_j)-1|$ over these points was below $5.1\times10^{-8}$ for every base in the table and both degrees. It was attained at base $100$ and degree $50$. For degree $70$ it was below $1.5\times10^{-8}$. On a grid with 7001 points of the same type the maximum was again below $5.1\times10^{-8}$. These residuals depend on the sampling. With 1500 equally spaced points the maxima at base $100$ were $9.6\times10^{-8}$ and $2.8\times10^{-8}$ for degrees $50$ and $70$. The digits shown in the table were the same in all four computations.

\begin{table}[ht]
\centering
\begin{tabular}{ccccc}
\toprule
$(b,c)$ & mean & $\max-\min$ & first harmonic & second harmonic\\\midrule
$(e,2)$ & $-1.128404$ & $2.873\times10^{-4}$ & $1.44\times10^{-4}$ & $1.4\times10^{-6}$\\
$(2,e)$ & $+1.128404$ & $2.873\times10^{-4}$ & $1.44\times10^{-4}$ & $1.3\times10^{-6}$\\
$(3,e)$ & $-0.192422$ & $7.29\times10^{-5}$ & $3.65\times10^{-5}$ & $3.4\times10^{-7}$\\
$(10,e)$ & $-1.136557$ & $6.34\times10^{-4}$ & $3.17\times10^{-4}$ & $3.1\times10^{-6}$\\
$(100,e)$ & $-1.600615$ & $1.139\times10^{-3}$ & $5.70\times10^{-4}$ & $5.8\times10^{-6}$\\
$(2,1.6)$ & $-3.383300$ & $3.10\times10^{-4}$ & $1.55\times10^{-4}$ & $1.5\times10^{-6}$\\
$(2.01,2)$ & $-0.031116$ & $5.67\times10^{-6}$ & $2.83\times10^{-6}$ & $2.7\times10^{-8}$\\
\bottomrule
\end{tabular}
\caption{The periodic function $P_{b,c}$. The last two columns are amplitudes.}\label{tab}
\end{table}
The mean for $(e,2)$ agrees with the value $-1.12840377\ldots$ computed to high precision in \cite[\S8]{TKG}. The first harmonic dominates in every case, which suggests that the minimal period is $1$. Extensive numerical data on these phases are also given in \cite{J1}.

For Walker's function we computed $\widehat G(x)=G(x)-G(0)$ from \eqref{W} and \eqref{gdef}. The values at $x=0.1,\dots,0.9$ agree with \cite[Table 3]{Wa} in the ten decimals compared. Against Kneser's function we found, for example,
\[\widehat G(0.5)=0.5022675335,\qquad A_e(0.5)+1=0.5015016,\]
and the difference $\widehat G-(A_e+1)$ on $[0,1]$ ranges from about $-1.3\times10^{-5}$ to $7.8\times10^{-4}$. Our value of $A_e'(0)$ is $0.915946$, whereas $G'(0)\approx0.915367$. The value for $G'(0)$ agrees with Finch's value $(g\circ h)'(0)=0.915366810692\ldots$ \cite[p.~5]{Finch}, where his $h$ is our $h_W$. The coefficients that Walker obtained by his matrix method, up to $0.91594583$ at order $80$, are close to $A_e'(0)$. This is suggestive, but the convergence of that method is not addressed here.

\section{Related work and questions}
\paragraph{The periodic drift.}
As far as we know, the preprints \cite{J1,J2,J3,J4} and the note \cite{TKG} have not been refereed. The oscillation for bases $2$ and $e$ was reported in 2009 \cite[posts 1 and 2]{TF}. Justus studies convergence in \cite{J1} and the circle map induced by $t\mapsto t+P_{b,c}(t)$ in \cite{J2}. A difficulty with iterating $\log_b$ on $T_c(n+t)$ is that the last few logarithms may cease to be real. For the Kneser branches with $b,c>\eta$, Justus \cite[Lemmas 1 and 2, Corollary 3]{J3} proves growth and positivity up to a fixed stopping level $J_0$. For $0\le t\le1$ and $n>J_0$, the Abel equation then gives
\[
 A_b(T_c(n+t))-n-t
 = A_b\bigl(\log_b^{\circ(n-J_0)}(T_c(n+t))\bigr)-J_0-t .
\]
This identity only uses the logarithms up to the stopping level. The offset argument in \cite[Lemma 5]{J3} assumes the phase law. Section~\ref{limit} proves convergence directly for the branches considered here.

\paragraph{The strip conjecture.}
For Kneser's branches our $P_{b,c}$ is the full phase $\Phi_{b,c}$ in \cite[eq.~(2)]{J4}. Indeed, both are obtained at each $t$ by taking the limit of $A_b(T_c(n+t))-n-t$ as $n\to\infty$. The symbol $P_{b,c}$ in that paper denotes the phase \emph{minus its mean}. Subtracting a constant does not affect analyticity.

Justus \cite[Observation 5.1]{J4} reports the decay of a finite range of Fourier modes. Observations 6.1 and 6.2 in the same paper suggested an isolated singularity. Proposition 6.3 assumes holomorphy in a strip, and Conjecture 6.6 predicts a strip of positive width.

By October 2026, Justus's repository \cite[commit \texttt{825a3c3}]{TKG} had attributed the apparent singularity to the numerical solver and marked Conjecture 6.6 as superseded. This correction removed the numerical support for the proposed singularity. The November note \cite[pp.~1, 11]{TKG} rules out the strip itself for $b\ne c$ by proving nowhere analyticity.

Theorem~\ref{A} also gives a sharp root bound. Writing $a_k=\int_0^1 P_{b,c}(t)e^{-2\pi i kt}\,dt$, we have
\[
 \limsup_{k\to\infty}|a_k|^{1/k}=1\qquad(b\ne c).
\]
Boundedness gives the upper bound. If the limsup were smaller, then $|a_k|\le e^{-\delta k}$ for some $\delta>0$ and all large $k$. Since $a_{-k}=\overline{a_k}$, the Fourier series would converge uniformly on compact subsets of $|\Im z|<\delta/(2\pi)$. By uniqueness of Fourier coefficients its sum would agree with the continuous phase on the real axis. This contradicts Theorem~\ref{A}. The note \cite[p.~1]{TKG} states finer estimates and membership in every Gevrey class of order $s>1$. We need none of those estimates.

\paragraph{Walker's construction.}
Walker \cite{Wa} proved smoothness of $h_W$. Trappmann and Kouznetsov \cite[pp.~22--23]{TK5} record a conjecture about failure of analyticity for the base-change limit $\mu_{a,b}=\lim_n\log_a^{\circ n}\circ\exp_b^{\circ n}$. The connection with Walker's method was also discussed in \cite{TFW}. Theorem~\ref{Ethm} concerns the specific functions $h_W$ and $g\circ h_W$ in Section~\ref{walker}.

\paragraph{Definability.}
Krapp and Kuhlmann \cite[Definition 3.1 and proof of Theorem 3.6]{KK} obtain the positive integers over the real numbers as the positive points where their transexponential fails to be $C^2$. Their axioms prescribe the exponential on $[0,1]$. Here both functions are real analytic, and each alone preserves o-minimality over the real field. We are not aware of an earlier proof that two distinct real analytic tetrations as in \eqref{abel} define the integers over the additive group. Remark~\ref{discrete} explains the connection with the general criterion of \cite{HD}.

Paulsen and Cowgill \cite{PC} show that tetrations to different bases, and also the fractional iterates that they produce, are incompatible within a Hardy field. We have not had access to the full text of \cite{PC} and rely on its abstract. No proof in this paper depends on it. Hieronymi \cite[Theorem 1.1]{H} proves that a transcendental entire function $f:\C^n\to\C$, viewed as a map $\R^{2n}\to\R^2$, defines $\Z$ over the real field. Our structures contain only real functions of a real variable, for which no such general statement holds. The complex exponential defines $\Z$, while the real exponential field is o-minimal \cite{W}. 

For one base, Fu \cite[Theorem 1.1]{F} fixes a strictly increasing analytic solution $\varphi$ of $\varphi(e^x)=\varphi(x)+1$ and proves that $\R_{\mathrm{an},\exp,\varphi}$ is o-minimal under a regularity assumption \cite[Theorem 2.8]{F}. The assumption is not established there. Chernikov, Kaplan and Padgett \cite[Theorem 1.1]{CKP} prove unconditionally that for every $c\le1$ and every real analytic Abel function $A$ for $x\mapsto e^x-c$ on $(0,\infty)$ with $A'>0$, the structure $(\R_{\rm an},A|_{[1,\infty)})$ is o-minimal. For $c<1$, the unique real analytic extension of $A$ to all of $\R$ is definable in the same structure \cite[Corollary 1.2]{CKP}. The restriction in their theorem cannot in general be dropped when $c=1$ \cite[Example 1.6]{CKP}. We use their o-minimality result only in Theorem~\ref{Fthm}(i) and Remark~6.5. Their paper is a recent preprint. Their separate rigidity result \cite[Theorem 8.3]{CKP} is not used here, and Theorem~\ref{pair} gives another proof of it.

\paragraph{Questions.}
\begin{enumerate}
\item Let $T$ be a real analytic tetration as in \eqref{abel}, and let $G_T\subseteq\R^2$ be its graph. Is the theory of $(\R;0,1,+,-,\cdot,<,G_T)$, which is o-minimal by Theorem~\ref{Fthm}, model complete in this language? Does the answer depend on the base or on the choice of the tetration at a fixed base?
\item Let $T_b$ and $T_c$ be Kneser's tetrations to distinct bases. Is the minimal period of $P_{b,c}$ always $1$?
\item For which other families of iterated functions, such as pentation, does a comparison of two members define $\Z$?
\end{enumerate}

\appendix
\section{A second proof for Kneser's functions}\label{app}
We give an independent proof that $P_{b,c}$ is not constant when $T_b$ and $T_c$ are Kneser's tetrations and $b\ne c$. It uses univalence instead of the dynamics of the exponential map. The notation is that of Section~\ref{facts}, and $m=f'(L)$ denotes the multiplier, with $|m|>1$ and $\arg m=\theta$. Two more facts are needed.
\begin{enumerate}[label=(F\arabic*),leftmargin=*,start=4]
\item\label{F4} \cite[(3.3) and Proposition 3.1]{K} If $z,w\in Q_b$ and $A_b(z)-A_b(w)\in\Z$, then either $z=w$ or $\{z,w\}=\{\zeta,f(\zeta)\}$ for some $\zeta\in\gamma$.
\item\label{F5} \cite[\S2.1]{K} $g_b^{\circ n}\to L$ locally uniformly on the upper half-plane.
\end{enumerate}
\begin{lem}\label{univ}
$A_b$ extends to a univalent holomorphic function on $U_b=\{\Re z>a_b\}$ that agrees with the real function $A_b$ on $U_b\cap\R$.
\end{lem}
\begin{proof}
Let $z\in U_b$ with $|z|>q_b$. Since $a_b>-q_b$, the point $z$ is not in $(-\infty,0]$. Moreover $\Re g_b(z)=\ln|z|/\lambda>\ln q_b/\lambda=a_b$, so $g_b(z)\in U_b$. Starting from $z_0=z\in U_b$, put $z_{j+1}=g_b(z_j)$ as long as $|z_j|>q_b$.

\emph{The process stops.} For real $z$ this is \ref{F2}. By symmetry, suppose that $\Im z>0$ and that the process never stops. By \ref{F5}, $z_j\to L$. Here $z_j\ne L$ because $|z_j|>q_b$, and $(z_{j+1}-L)/(z_j-L)\to1/m$. Since $\Re z_j>a_b$ for all $j$, we may choose $\alpha_j=\arg(z_j-L)$ in $(-\pi/2,\pi/2)$. Then $\alpha_{j+1}-\alpha_j$ lies in $(-\pi,\pi)$ and is congruent to $-\theta+o(1)$ modulo $2\pi$. As $0<\theta<\pi$, it equals $-\theta+o(1)$, which contradicts the boundedness of $\alpha_j$.

\emph{Holomorphy.} Let $n=n(z)$ be the first index with $|z_n|\le q_b$, and put $A_b(z)=A_b(z_n)+n$. This is holomorphic wherever $n$ is locally constant. Otherwise $|z_n|=q_b$, so $z_n\in\Gamma$, and nearby points stop after $n$ or $n+1$ steps. The equation in \ref{F1} is an identity of germs along $\gamma$, so the two expressions agree. On the real axis this is the continuation in \ref{F2}.

\emph{Univalence.} Suppose $A_b(z)=A_b(w)$, with stopping indices $n$ and $k$. Then $z_n,w_k\in U_b\cap Q_b=Q_b\setminus\gamma$ and $A_b(z_n)-A_b(w_k)\in\Z$. Any pair $\{\zeta,f(\zeta)\}$ in \ref{F4} contains a point of $\gamma$, so $z_n=w_k$. Hence $n=k$, and $z=w$ because the principal logarithm is injective.
\end{proof}
We need the classical estimates in the following form.
\begin{lem}\label{koebe}
Let $F$ be univalent on $\{\Re z>\alpha\}$ and real with $F'>0$ on $(\alpha,\infty)$. Let $x>\alpha$, $r=x-\alpha$ and $\rho=rF'(x)/4$.
\begin{enumerate}[label=(\roman*)]
\item $|F''(x)/F'(x)|\le4/r$.
\item If $|z-x|\le s<r$, then $|F(z)-F(x)|\le sF'(x)/(1-s/r)^2$.
\item The germ of $F^{-1}$ at $F(x)$ extends holomorphically to $|w-F(x)|<\rho$, and $|F^{-1}(w)-x|\le r/2$ if $|w-F(x)|\le\rho/2$.
\end{enumerate}
\end{lem}
\begin{proof}
The function $\Phi(\zeta)=(F(x+r\zeta)-F(x))/(rF'(x))=\zeta+a_2\zeta^2+\cdots$ is univalent on the unit disk. Thus $|a_2|\le2$, $|\Phi(\zeta)|\le|\zeta|/(1-|\zeta|)^2$ and the image of $\Phi$ contains $|\omega|<\frac14$ \cite[Chapter 2]{D}. The first two facts give (i) and (ii). The third shows that $F$ maps $|z-x|<r$ onto a set containing $|w-F(x)|<\rho$. The inverse is univalent there, with derivative $1/F'(x)$ at the center. The growth estimate for this inverse gives
\[|F^{-1}(w)-x|\le\frac{1}{F'(x)}\cdot\frac{\rho/2}{(1-1/2)^2}=\frac r2\qquad(|w-F(x)|\le\rho/2).\qedhere\]
\end{proof}
\begin{lem}[Transfer]\label{transfer}
For $i=1,2$ let $F_i$ be univalent on $\{\Re z>\alpha_i\}$ and real with $F_i'>0$ on $(\alpha_i,\infty)$. Let $h:[X,\infty)\to(\alpha_2,\infty)$ be continuous with $F_2(h(x))=F_1(x)$ and $h(x)=\kappa x+\beta+o(1)$, where $\kappa>0$. Then for every $\sigma>0$ there is $X_\sigma$ such that $h$ extends holomorphically to $\{\Re z>X_\sigma,\ |\Im z|<\sigma\}$, and the extension satisfies $|h(z)|=O(\Re z)$ there.
\end{lem}
\begin{proof}
Locally $h=F_2^{-1}\circ F_1$, so $h$ is real analytic for $x>\max(X,\alpha_1)$, with
\[h'(x)=F_1'(x)/F_2'(h(x))>0.\] Integrate Lemma~\ref{koebe}(i) over $[x,x+1]$ for $F_1$ and over $[h(x),h(x+1)]$, whose length is bounded, for $F_2$. This gives $h'(y)/h'(x)=1+O(1/x)$ uniformly for $y\in[x,x+1]$. Some such $y$ satisfies $h'(y)=h(x+1)-h(x)\to\kappa$. Therefore $h'(x)\to\kappa$.

For large $x$ and $|z-x|\le\sigma$, Lemma~\ref{koebe}(ii) yields
\[|F_1(z)-F_1(x)|\le2\sigma F_1'(x)=2\sigma h'(x)F_2'(h(x))\le4\sigma\kappa F_2'(h(x))\le\tfrac18(h(x)-\alpha_2)F_2'(h(x)).\]
The last expression is $\rho/2$ in Lemma~\ref{koebe}(iii) for $F_2$ at the point $h(x)$. Choose $X_\sigma$ so that all this holds for $x\ge X_\sigma$ and so that $X_\sigma-\sigma>\max(X,\alpha_1)$. For every center $x\ge X_\sigma$ the function $F_2^{-1}\circ F_1$ is then defined and holomorphic on $|z-x|<\sigma$, and differs from $h(x)$ by at most $(h(x)-\alpha_2)/2$. The real points of this disk lie in $(\max(X,\alpha_1),\infty)$, where $h$ is defined and real analytic, so the function equals $h$ there. Two such disks that meet have a connected intersection containing real points, where both functions equal $h$. The disks with centers $x>X_\sigma$ cover $\{\Re z>X_\sigma,\ |\Im z|<\sigma\}$ and define one holomorphic function on it. Taking $x=\Re z$ gives the bound.
\end{proof}

\begin{lem}[Rigidity]\label{rigid}
Let $c>1$, $\sigma>\pi/(2\ln c)$ and $\Sigma=\{\Re z>X,\ |\Im z|<\sigma\}$. Let $u$ be holomorphic on $\Sigma$ with $|u(z)|\le Ke^{K\Re z}$ for some $K>0$. If $u(x)=O(\exp(-\delta c^x))$ as $x\to\infty$ along the reals, for some $\delta>0$, then $u\equiv0$.
\end{lem}
\begin{proof}
Choose $p$ with $1<p<2\sigma\ln c/\pi$ and $M>\max(1,c^X)$. For $\Re Z\ge1$ define
\[z(Z)=\frac{\ln M+p\Log Z}{\ln c}.\]
This is holomorphic, $\Re z(Z)\ge\ln M/\ln c>X$ and $|\Im z(Z)|<p\pi/(2\ln c)<\sigma$, so $z(Z)\in\Sigma$. Since $\Re z(Z)=\log_c(M|Z|^p)$, the function $u(z(Z))$ is bounded by a constant times a power of $|Z|$. For a suitable $k\in\N$ the function $w(Z)=Z^{-k}u(z(Z))$ is therefore bounded, say $|w|\le M_0$.

For real $Z\geq1$ the point $z(Z)$ is real and $c^{z(Z)}=MZ^p$, whence $w(Z)=O(\exp(-\delta MZ^p))$. No decay is claimed for other $Z$. Let $N>0$ and $F_N(Z)=w(Z)e^{NZ}$. On the line $\Re Z=1$ we have $|F_N|\le M_0e^N$, and on the real ray $F_N$ is bounded because $p>1$. As $F_N$ has exponential type, the Phragm\'en--Lindel\"of principle in the two quarter-planes shows that $F_N$ is bounded on $\Re Z\ge1$. The same principle for bounded functions on a half-plane improves the bound to $|F_N|\le M_0e^N$. Thus $|w(Z)|\le M_0e^{-N(\Re Z-1)}$ for every $N$, and $w\equiv0$. The identity theorem gives $u\equiv0$ on $\Sigma$.
\end{proof}
The width of the strip matters here. On the strip $|\Im z|<\pi/(2\ln c)$, which corresponds to the half-plane $\Re Y>0$, the function $\exp(-\delta c^z)$ is bounded and decays at exactly the given rate.
\begin{proof}[Second proof that $P_{b,c}$ is not constant]
Let $b\neq c$ and suppose that $P_{b,c}$ equals a constant $C$. By \eqref{Pdef}, $A_b(h(x))=A_c(x)+C$ for $x\ge X$. By Lemma~\ref{univ} we may apply Lemma~\ref{transfer} with $F_1=A_c+C$, $F_2=A_b$ and $\sigma=\pi/\ln c$, after increasing $X$ so that $h>a_b$ on $[X,\infty)$. So $h$ extends holomorphically to a half-strip $\{\Re z>X',\ |\Im z|<\pi/\ln c\}$, with $|h(z)|=O(\Re z)$. Increase $X'$ so that $X'\ge0$ and $c^{X'}>|\kappa'|/\kappa$. For $Y=c^z$ we have $|\arg Y|<\pi$ and $|Y|>|\kappa'|/\kappa$. If $\kappa Y+\kappa'=-s$ with $s\ge0$, then $Y$ is real, hence positive, and $Y=-(s+\kappa')/\kappa\le|\kappa'|/\kappa$, a contradiction. Thus
\[u(z)=h(z)-\frac{\Log(\kappa c^z+\kappa')}{\ln b}\]
is holomorphic on the half-strip. There
\[0<\kappa c^{X'}-|\kappa'|\le|\kappa c^z+\kappa'|\le\kappa c^{\Re z}+|\kappa'|,\]
so the logarithm is $O(1+\Re z)$ and $u$ satisfies the growth condition of Lemma~\ref{rigid}. For large real $x$ we have $h(x)=\log_bh(c^x)$, and \eqref{est} at the point $c^x$ gives $h(c^x)=\kappa c^x+\kappa'+O(\exp(-c^x\ln c))$. Hence $u(x)=O(\exp(-c^x\ln c))$, and $u\equiv0$ by Lemma~\ref{rigid}.

For large real $x$ we now have $b^{h(x)}=\kappa c^x+\kappa'$, while $b^{h(x)}=h(c^x)$ by Proposition~\ref{h}. Hence $h(y)=\kappa y+\kappa'$ for all large $y$. Inserting this value of $h(x)$ in the first identity and using $b^\kappa=c$ and $b^{\kappa'}=\kappa$, we get $\kappa c^x+\kappa'=b^{\kappa x+\kappa'}=\kappa c^x$. So $\kappa'=0$ and $\kappa=1$, that is, $b=c$.
\end{proof}

\clearpage\section*{AI use disclosure}
\begingroup\fontsize{10.5}{12.8}\selectfont
\noindent\textbf{Research questions and early reviews.}
Google Gemini Helium suggested asking whether $\Tet$ is decidable and whether it defines $\Z$. It reviewed a preliminary note. Google Gemini Neon reviewed a revision of the note and two drafts of this paper. It identified an error in an earlier proof concerning Walker's function. That proof was replaced. These reviews did not cover Section~\ref{nowhere}, the present proof of Theorem~\ref{Ethm}, or Theorem~\ref{Dthm} for arbitrary real analytic tetrations.

\medskip\noindent\textbf{Proof development and writing.}
Anthropic Claude proposed recovering $\Z$ from the periods of the drift, formulated the results, developed and checked proofs, performed computations, searched the literature and drafted and revised the manuscript. This work included the use of Claude Opus 5.6 on earlier drafts. The proof in Section~\ref{nowhere} follows the November research note~\cite{TKG} except for the last step of Theorem~\ref{na}, described below.

\medskip\noindent\textbf{Proof and numerical checks.}
OpenAI ChatGPT (GPT-6.3 Astra) corrected the branch choice in the proof of Lemma~\ref{rigid}, observed that the order need not be assumed in Theorem~\ref{Dthm} and Corollary~\ref{Wdef}, and supplied the Turing reducibility argument following Theorem~\ref{Cthm}. It independently recomputed the data in Section~\ref{num}, checked the revisions and reproduced the reported residuals. It also suggested a clarification of Remark~\ref{contrem} and the proof of strict monotonicity given there.

ChatGPT initially lacked access to the full text of~\cite{TKG}. Once a copy from the cited repository commit was available, it checked the revised Remark~\ref{contrem}, compared Section~\ref{nowhere} with the fixed-disk proof on page~11 of~\cite{TKG}, and checked the cited statements and numerical mean against the note. It did not independently verify all results in the note.

\medskip\noindent\textbf{Theorems F and 6.6.}
ChatGPT located the preprint by Chernikov, Kaplan and Padgett~\cite{CKP} and used an affine change of variable to apply their Theorem 1.1 and Corollary 1.2 to a question left open in an earlier draft. It proposed combining this application with Theorem D and an observation on same-base tetrations from an earlier note by Claude. It derived Theorem 6.6 from~\cite[Theorem 8.3]{CKP} and Lemma 6.1. Claude Opus 5.6 independently identified the same application and the dichotomy in Theorem F, and drafted Theorem F, Proposition 6.4 and Remark 6.5.

ChatGPT corrected the description of~\cite[Theorem 1.1]{CKP} in Section~9, reformulated the first question there and supplied a proof of Theorem 6.6. Claude checked the proof and replaced the appeal to~\cite[Theorem 8.3]{CKP} with Theorem 4.1 for $\min(p,q)<1$. ChatGPT reviewed this argument and drafted a bounded-orbit lemma for the remaining case $p\ne q$, $p,q\ge1$. Claude checked the lemma and modified the orbit to end at a complex fixed point. This removed the restriction $p>-1$ and the use of Julia sets from Theorem 4.1 and yielded the last assertion of Theorem 6.6. ChatGPT reviewed both revised proofs, including the construction of preimages of the fixed point, and suggested wording for Theorem 4.1. Neither model independently verified the full proof of the main theorem of~\cite{CKP}.

\medskip\noindent\textbf{Literature review and revisions.}
Claude pointed out the application of Hieronymi's Theorem 1.8 and earlier work on Walker's method. Gemini identified work by Krapp and Kuhlmann and by Finch. Both flagged the missing citation to Cui, Huang and Wang. ChatGPT compared these suggestions with the sources, examined~\cite{J3,J4,TKG} and drafted Remark~\ref{discrete}, the parameter elimination argument and the comparison with Conjecture 6.6 of~\cite{J4}.

ChatGPT reconstructed the \TeX{} source from an earlier source file and a PDF. It compared the reconstruction with the PDF, restored the superscript in $G^+$ in Theorem~\ref{pair}, reviewed arguments and selected citations, repeated numerical comparisons and clarified the exposition. Following further reviews by Claude and Gemini, ChatGPT checked the correction to the numerical evidence in Justus's repository flagged by Claude, revised Section~9 and updated the references.

\endgroup
\end{document}